\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{RGB}{23,46,61}
\definecolor{link}{RGB}{0,89,96}
\usepackage[colorlinks=true,citecolor=link,linkcolor=link,urlcolor=link,pdfauthor={Rui Hao},pdftitle={Two factor windows in short Goldbach decompositions}]{hyperref}
\usepackage{titlesec}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.7em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{link}}{\thesubsection}{.65em}{}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\mathcal H}
\newcommand{\SSS}{\mathfrak S}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ph}{\varphi}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\eul}{\mathrm e^\gamma}
\newcommand{\eps}{\varepsilon}
\newcommand{\Om}{\Omega}

\newcommand{\smallurl}[1]{{\small\url{#1}}}
\begin{document}
\thispagestyle{plain}
\noindent{\small\color{link}\textsc{Analytic number theory}\hfill December 28, 2026}
\par\vspace{10pt}\noindent{\color{ink}\LARGE\bfseries Two factor windows in short\\[2pt] Goldbach decompositions\par}
\vspace{6pt}\noindent{\large Rui Hao}\par\vspace{8pt}
\noindent\textbf{Abstract.}
Write $X=D^2$, $M=\operatorname{lcm}(1,\ldots,D)$ and $m=1+M(t+1)$.
We count ordered pairs $(t,h)$ with $m$ composite, $X/2<h<X$ and $h-1,m-h$ prime.
The number $h+1$ may be prime or a product of two primes with smaller
factor in $[X^{0.301},X^{0.49998})$. Divide $m+h$ by that smaller factor
when present. The quotient $Y$ may be prime or a product of two primes
with smaller factor in $[Y^{0.19},Y^{0.49999})$. For $K\le t<2K$ and
sufficiently large $D\le A_0\log\log K$, this count
has order $KX/\log^2 K$. The estimate survives simultaneous exclusions
of factors subject to two reciprocal-sum bounds. A separate comparison bounds the exponents
attainable by a specified class of finite sieve recursions. The count
does not establish that $h+1$ is prime for unbounded $D$.


\section{The two restrictions}
In our family $2m=(m-h)+(m+h)$, every prime up to $D$ divides $m-1$.
Consequently the possible small divisors of the right summand are
visible already in $h+1$. The previous count \cite{third} allowed
a prime divisor $r$ between $(h-1)^{1/10}$ and $D$ with prime cofactor
above $D$, and required at most two prime factors of the outer quotient,
each at least $K^{1/10}$. We narrow both ranges and exclude products
near the square root at both scales. Our second question is how far a
particular proof of the inner estimate can go as the lower cutoff rises.

Fix $A_0>0$. The parameters $D,K,t,h$ are integers. Throughout,
\[
 8\le D\le A_0\log\log K,\quad X=D^2,\quad K\le t<2K,\quad
 M=\operatorname{lcm}(1,\ldots,D),\quad m=1+M(t+1).
\]
Write $\PP$ for the primes. Let $\HH$ consist of $X/2<h<X$ with
$h-1\in\PP$ and one of the following properties.
\begin{equation}\label{inner}
\begin{aligned}
 &h+1\in\PP,\quad r=1,\\
 &h+1=rs,\quad r,s\in\PP,\quad X^{.301}\le r<X^{.49998},\quad s>D .
\end{aligned}
\end{equation}
The value $r=r(h)$ is unique. For each $h\in\HH$ count the $t$ for
which $m$ is composite, $m-h\in\PP$, and
\begin{equation}\label{outer}
 Y=(m+h)/r\in\PP\quad\text{or}\quad
 Y=pq,\quad p,q\in\PP,\quad Y^{.19}\le p<Y^{.49999}<q .
\end{equation}
Denote the count by $N(h)$. The quotient is integral since $r$ divides
both $M$ and $h+1$.

\begin{theorem}\label{main}
For sufficiently large $D$ and $K$ in this range, uniformly in $h\in\HH$,
\[
 |\HH|\asymp\frac{X}{\log^2 D},\qquad
 N(h)\asymp_{A_0}K\left(\frac{\log D}{\log K}\right)^2,\qquad
 \sum_{h\in\HH}N(h)\asymp_{A_0}\frac{KX}{\log^2 K}.
\]
One may discard offsets with $r\in\mathcal R$ and then pairs with $Y=pq$
and $p\in\mathcal P_h$, where the sets contain only eligible prime factors and
\begin{equation}\label{budgets}
 \sum_{r\in\mathcal R}\frac{1}{r(1-\log_X r)}\le\frac1{25000},\qquad
 \sup_h\sum_{p\in\mathcal P_h}\frac{1}{p(1-\log_K p)}\le\frac1{25000}.
\end{equation}
The three estimates hold for the remaining offsets and pairs.
The exclusions may depend on all the data.
\end{theorem}

The inner window reads $D^{.602}\le r<D^{.99996}$. For large $D$,
$s>X^{.50002}/2>D$ automatically. In the outer window $q>Y^{.50001}$
and $Y>K$, so both factors exceed $K^{1/10}$. Thus these are stronger
conditions on the same ordered pairs. No lower bound for either branch
separately follows by splitting the total. In particular it remains open
whether the class $r=1$ occurs for arbitrarily large $D$.

\subsection{How the two estimates combine}
For forms $L_i(n)=a_i n+b_i$ let $\nu(l)$ count the roots of $L_1L_2$
modulo a prime $l$. Put
\[
 \SSS=\prod_l\frac{1-\nu(l)/l}{(1-1/l)^2},\qquad B=\SSS x/\log^2 x.
\]
We call the pair admissible if $\nu(l)<l$ for all $l$. Define
$C_2=\prod_{l>2}(1-(l-1)^{-2})$ and $H_X=C_2X/\log^2X$.

\begin{prop}\label{ip}
The inner count has $\liminf_{D\to\infty}|\HH|/H_X>.000165$.
Excluding $\mathcal R$ costs at most
$4H_X\sum_{r\in\mathcal R}1/[r(1-\log_X r)]+o(H_X)$, uniformly.
\end{prop}
\begin{prop}\label{op}
Suppose the pair is admissible, $a_1b_2\ne a_2b_1$ and
$1\le a_i,b_i\le(\log x)^C$ are integers, with $C$ fixed.
For $x\le n<2x$ count $L_1(n)\in\PP$ and $Y=L_2(n)$ as in \eqref{outer}.
The lower limit of the count divided by $4B$ exceeds $.000046$, uniformly.
Excluding eligible smaller factors in any set $\mathcal P$ costs at most
$4B\sum_{p\in\mathcal P}1/[p(1-\log_x p)]+o(B)$, uniformly.
\end{prop}

\begin{proof}[Proof of Theorem \ref{main} from the propositions]
The remaining margins in their respective units exceed $.000005$ and
$.000006$. For an upper bound on $|\HH|$, sieve $h$ against $1,-1$
modulo primes below $X^{.1}$. The upper bound sieve for intervals
\cite[Lemma 3.2]{tt} and Mertens' theorem give $O(H_X)$.

Take $x=K$ and the forms $Mt+M+1-h$ and $(M/r)t+(M+h+1)/r$.
Their determinant is $2Mh/r$. The prime number theorem gives
$\log M\sim D$, hence positive coefficients of polylogarithmic size.
For primes $l\le D$ other than $r$ there are no roots. If $r>1$,
then $r^2>D$, $r\nmid M/r$, and the first form is $2\bmod r$, so
there is one root. For $l>D$ two roots coincide precisely when $l\mid h$,
which happens for at most one such prime. Thus the pair is admissible and
$\SSS\asymp(\log D)^2$. The same interval sieve on $D<l<K^{.1}$,
excluding $m\equiv\pm h\bmod l$, gives $O(K(\log D/\log K)^2)$.
For prime centers one also excludes $0$, yielding
$O(K(\log D/\log K)^3)$. The possible exceptional prime costs only a
bounded factor. Subtract this last estimate and sum over the offsets.
\end{proof}

A size condition implying \eqref{budgets} is
$|\mathcal R|\le D^{.602016}$ and $|\mathcal P_h|\le K^{.190006}$.
Split at $X^{.3010082}$ and $K^{.1900061}$. Above the splits, cardinality
times the largest summand is $o(1)$. Below them, partial summation
gives at most the integrals of $1/[u(1-u)]$ over
$[.301,.3010082]$ and $[.19,.1900061]$, up to $o(1)$.
In each case length times the value at the left endpoint is $<1/25000$.

\section{Sieve estimates used at both scales}
Let $P^-(n)$ be the least prime divisor, with $P^-(1)=\infty$.
Write $\Om(n)$ for the number of prime factors with multiplicity.
We recall explicitly which estimates we use.

\subsection{One-dimensional sieve}
For a squarefree divisor with descending prime factors $p_1>\cdots>p_k$,
use the M\"obius weight if $p_1\cdots p_{i-1}p_i^3<R$ at every odd
position for the upper sieve, and at every even position for the lower
sieve. Use zero otherwise. With local densities $g(l)$ and
$V(z)=\prod_{l<z}(1-g(l))$, the main factors for these Rosser weights
are at most $V(z)(F(s)+o(1))$ and at least $V(z)(f(s)+o(1))$,
respectively, where $s=\log R/\log z$. We use the bounds for
$s\ge1$ and $s\ge2$, respectively, under the dimension-one product
condition of \cite[(4.15)--(4.22)]{kt}. The odd-prime densities
$1/(l-1)$ satisfy that condition by Mertens' theorem. Decreasing
densities preserves the product bound. At 2 the density is at most $1/2$.

Set $G(s)=sF(s)/(2\eul)$, $J(s)=sf(s)/(2\eul)$, using the conventions
\begin{equation}\label{delay}
\begin{aligned}
 G(s)&=1\quad(0<s\le3), & G'(s)&=J(s-1)/(s-1)\quad(s>3),\\
 J(s)&=0\quad(0<s\le2), & J'(s)&=G(s-1)/(s-1)\quad(s>2).
\end{aligned}
\end{equation}
See also \cite[Appendix A]{ms}. The ratio $G(s)/s$ decreases and
$J(s)/s$ is nondecreasing. For $1\le s<2$ one may lower the upper
sieve cutoff to $\sqrt R$ with the same normalized coefficient.
Below we keep the true sieve parameter in main terms, even when a
correction is replaced by a step function.

\subsection{Separating constraints}
We will separate a fixed number of comparisons of monomials in integer
variables of size $x^{O(1)}$. Exponents in comparisons between variables
are rational and fixed. Clear denominators and put the entire variable
part on the left. The possible ratios have height at most $x^C$ for
some fixed $C$. Distinct logarithms are separated by $\gg x^{-3C}$.
Move a boundary between the last accepted and first rejected attainable
values, treating equality according to the stated convention. A finer
mesh, for instance $x^{-4C}$ after enlarging $C$, lets one test the
rounded sum of the logarithms exactly. Use an interval in a cyclic group
of polynomial size large enough to avoid wraparound. By the geometric
sum bound the normalized Fourier coefficients have total absolute
value $O(\log x)$. Thus the comparisons separate at a cost of a fixed
power of $\log x$ in coefficient norm. This argument allows arbitrary
constant thresholds and individual subset restrictions on one variable.

\begin{lemma}\label{conv}
Consider products $v\asymp Y_0$, $x\ll Y_0\ll x(\log x)^C$, of a
bounded number of primes and possibly one additional integer $d$.
Every prime factor of every nonunit entry is at least $x^\kappa$ for
fixed $\kappa>0$. Allow bounded individual weights, including an arbitrary
subset restriction on $d$, and finitely many comparisons as above.
One prime position is unweighted and free, with the product of the
other entries at least $x^\kappa$. Let $w(v)$ be the sum of representation
weights. For all fixed $\eps,H>0$,
\begin{equation}\label{bv}
 \sum_{q\le x^{1/2-\eps}}\max_{(b,q)=1}
 \left|\sum_{v\equiv b\bmod q}w(v)-\frac{\sum_v w(v)}{\ph(q)}\right|
 \ll x(\log x)^{-H}.
\end{equation}
\end{lemma}
\begin{proof}
The number of representations is bounded in terms of the fixed
parameters. A principal character omits products sharing a factor with
$q$. For each $v$ the sum of $1/\ph(q)$ over such moduli is
$O_\kappa(x^{-\kappa}\log x)$ by summing over its prime divisors.
For other characters write $q=jf$ with primitive conductor $f>1$,
using $\ph(jf)\ge\ph(j)\ph(f)$.

When $f\le(\log x)^L$, the coprimality restriction with $j$ can be
dropped at the preceding cost times a fixed logarithmic power. Fixing
the other entries leaves a bounded union of intervals for the free prime.
Siegel--Walfisz gives any logarithmic saving, since that prime is at least
$x^\kappa$. Sum the reciprocals of the fixed entries. For
$F_0\le f<2F_0$ above the cutoff, split dyadically and separate the
comparisons. Put the free prime on one side and all other entries on
the other, imposing coprimality with $j$ on each side. Their lengths
$U,V$ satisfy $UV\ll Y_0$ and $\max(U,V)\ll Y_0 x^{-\kappa}$.
Cauchy--Schwarz and the multiplicative large sieve
\cite[Theorems 10.11 and 16.2]{ked} bound the sum for fixed $j$,
apart from logarithmic powers, by
\[
 \frac{\sqrt{UV(U+F_0^2)(V+F_0^2)}}{F_0}
 \ll Y_0/F_0+\sqrt{Y_0U}+\sqrt{Y_0V}+F_0\sqrt{Y_0}.
\]
Here $1/\ph(f)\le f/(F_0\ph(f))$. The last three terms save a power.
Taking $L$ large covers the losses including $\sum_j1/\ph(j)\ll\log x$.
\end{proof}

\subsection{Mass of ordered prime products}
In an interval $[cx+e,2cx+e)$ with $1\le c,e\le(\log x)^C$, divide
counts by $cx/\log x$. For sorted products of $j$ primes with exponents
$t_i=\log_x p_i$ bounded away from zero, the limiting measure is
\begin{equation}\label{mass}
 \frac{\dd t_1\cdots\dd t_{j-1}}{t_1\cdots t_j},\qquad
 t_1\le\cdots\le t_j,\quad t_j=1-\sum_{i<j}t_i .
\end{equation}
Indeed, apply the prime number theorem to the last factor and partial
summation to the others. A strip of width $o(1)$ about an ordering
boundary costs $o(1)$ by the same reciprocal sums, first enlarging it
to fixed width and then shrinking. Equal factors contribute a power
saving by summing $1/p^2$. All estimates are uniform for the stated
coefficients. The same proof applies to a fixed positive proportion
of $[1,x]$, with its length replacing $cx$. For arbitrary subsets of
the smaller prime in a two-prime product we use the uniform upper bound
from counting the larger prime before summing over the subset.

\section{Assigning the prime factors of the inner moduli}
Write $x_1\ge\cdots\ge x_k>0$, $S_i=\sum_{j\le i}x_j$. A list has
budget $d$ if $S_{i-1}+2x_i\le d$ for every $i$. Both sieve supports
have this property in logarithmic coordinates. At a position without
a cubic restriction use the preceding cubic and the ordering, and for
the first lower position use $z^2\le R$.

\begin{lemma}\label{alloc}
Let $4/7\le d\le5/8$, $L=1-d$, $U=2L/3$, $V=2d-1$, $g=U-V$.
Take a list of budget $d$. From some prefix choose entries of sum
$b_0\le U$ such that the unchosen prefix in its original order has
budget $L$. Suppose $b_0\ge V$ or every subsequent entry is at most $g$.
Then for every $0\le n\le1/3$ the list splits into three groups with sums
$A,B',C'$ satisfying
\begin{equation}\label{caps}
 A\le n,\qquad 2n+B'+2C'\le1,\qquad 2n+5B'+2C'\le2.
\end{equation}
\end{lemma}
\begin{proof}
A list of budget $d$ fits greedily into any two nonnegative capacities
of sum $d$, since the remaining sum of capacities is at least twice
the next entry. If $n\ge d-U$, take $n,d-n,0$ as capacities. They
satisfy \eqref{caps}.

Otherwise plan the chosen prefix entries in the second group and pack
the unchosen ones into capacities $n,L-n$. Follow this plan in order
until either the second sum reaches $V$ or the third reaches $d-U-n$.
In the first case freeze the second sum $b$ and finish with capacities
$n,d-n-b$ for the other groups. The third sum so far is below $d-U-n$.
In the second case freeze the third sum $c$ and use $n,d-n-c$.
The second sum so far is below $V$. The remaining capacities therefore
accommodate the entries already placed. Greedy completion works by
the original budget. In either case the final capacities have the form
$(n,b',d-n-b')$ with $V\le b'\le U$, giving \eqref{caps}.

If neither threshold has been reached at the end of the prefix, add
subsequent entries to the second group until reaching $V$. The overshoot
is at most $g$, so the total is at most $U$. If this never happens
the bounds $B'\le U$ and $C'<d-U-n$ suffice.
\end{proof}

At $d=4/7$ choose the first entry if it is at least $1/7$, and the
empty prefix otherwise. For a first entry $.08\le t\le.28$ use
\begin{equation}\label{tau}
 \tau(t)=\max\{4/7,\min((1+t)/2,1-3t/2)\}.
\end{equation}
Here $2t\le\tau(t)$, and if $\tau>4/7$ the first entry lies in $[V,U]$.
The interval $[V,U]$ and the nonconstant branch of \eqref{tau}
agree with Lichtman's formulas at spectral parameter zero
\cite[Proposition 6.5 and (6.6)--(6.7)]{lichtman}.
For a related application to almost twin primes see
\cite[Section 2]{li}. Here we allow subsets of a longer prefix.

\subsection{A finite test with three specified entries}
Suppose the first three entries are $t,u,v$ and the rest come from an
upper sieve of remaining budget $d-t-u-v$. Its first two entries $w,y$,
padded by zeros if absent, satisfy
\[
 0\le y\le w\le\min(v,(d-t-u-v)/3).
\]
For a box in $t,u,v$, run through the eight subsets. Check the unchosen
budget with upper endpoints. If the chosen sum ranges in $[b_-,b_+]$
and $b_+\le U$, then $b_-\ge V$ finishes the test. Otherwise this
subset handles $w\le g$, and by also choosing $w$ it handles
$V-b_-\le w\le U-b_+$. Take the union. Use the largest possible bound
on $w$, from the upper endpoint of $v$ and the lower endpoints of
$t,u,v$ in the other expression.

For a gap $[l,h]$ repeat the test on all sixteen subsets of the first
four positions, with $w\in[l,h]$ and $0\le y\le h$. If $w$ is unchosen,
include twice $h$ after the preceding unchosen sum in the budget test.
If chosen, add $l,h$ to the two sum endpoints. We allow up to three
bisections of a gap. Acceptance gives the required grouping for each
actual list by Lemma \ref{alloc}. Failure simply forgoes an improvement.
For the integral below the budget condition on the three specified
positions is checked separately.

\section{Distribution for the inner count}\label{dist}
We give the details because applying a theorem for primes alone to the
reverse products, or using just the sizes of three factors of a modulus,
would leave a gap.

Set $x_0=X/2$, $\rho=1-\xi$ with $0<\xi<10^{-4}$,
$\delta=\sigma=\xi/1000$, $\eps=\delta/100$, and fix $0<\eta\ll\sigma$.
In the inner calculation a normalized exponent $t$ denotes $X^{\rho t}$.
We use an auxiliary sieve on odd primes below $X^\eta$ of level $X^\sigma$.
Use the main sieve on the remaining primes up to the indicated cutoff,
with level $X^{\rho(d-\sum t_i)}$ after any prescribed prime positions.
If the upper and lower weights evaluated at an integer are $U_i,L_i$
for the two sieves, use $U_0U_1$ above and
\[
 L_0U_1+U_0L_1-U_0U_1
\]
below. This follows by bounding the two errors against the true indicators.
In the lower main term the coefficient of the large upper factor is
the difference of the two small factors. Its absolute value relative to
the small sieve product tends to zero as $\eta/\sigma\to0$, since
$F(s),f(s)\to1$. Take the large-scale limit first.

\subsection{The convolution estimate}
In \cite[Definition 4.3 and Proposition 4.4]{pas}, take the fixed residue
$a=-2$ for primes and $a=2$ for the reverse products. For lengths
$NM'\asymp x_0$ the conditions on the three dyadic modulus lengths are
\begin{equation}\label{pas}
 Q_1\le N x_0^{-\eps},\quad N^2Q_2Q_3^2\le x_0^{1-15\eps},
 \quad N^2Q_2^5Q_3^2\le x_0^{2-40\eps}.
\end{equation}
The estimate saves any power of $\log X$ on scale $X$ for the signed
sum of
$\ind_{mn\equiv a\bmod q}-\ind_{(mn,q)=1}/\ph(q)$,
$q=q_1q_2q_3$, against five separate 1-bounded sequences. Each $q_i$
must be odd. The sequence of length $N$ must be supported on integers
with $P^-\ge z_0=x_0^{1/(\log\log x_0)^3}$ and satisfy Siegel--Walfisz
also after imposing coprimality with an arbitrary integer $d_0$, at
cost $\tau_2(d_0)^{O(1)}$ where $\tau_2$ is the divisor function.

For $N=X^\alpha$, $2\delta\le\alpha\le1/3+\delta$, use
$n=\max(0,\alpha-2\xi/5)/\rho\le1/3$ in \eqref{caps}.
The actual exponents $A_1,A_2,A_3$ are the group sums times $\rho$.
The first group is empty or $A_1\le\alpha-2\xi/5$, and
\[
 2\alpha+A_2+2A_3\le\rho+4\xi/5,\qquad
 2\alpha+5A_2+2A_3\le2\rho+4\xi/5.
\]
Adding the small sieve modulus to group two costs at most $5\sigma$.
There is strict slack in \eqref{pas}, including fixed factors in lengths.
For the pure upper support used in reverse at level $X^{3\rho/5}$
we may instead apply \cite[Proposition 5.2]{pas} with parameter
$\delta'=\xi/100$ and scale $x_0$. Indeed
$X^{3\rho/5}\le x_0^{3/5-50\delta'}$ for large $X$, and the short
prime here has length between $X^{.27}$ and $O(X^{1/3})$.
The slack $\delta'$ in (5.3) there absorbs $5\sigma$ and $40\eps$.

To pass from a factorization to coefficients, fix the number of large
prime positions, bounded in terms of $\eta$, and put each in a dyadic
interval. For each nonempty constrained box and each $N$, choose one
feasible representative and use its assignment throughout that box.
The products change by bounded factors. Separate all order, support,
level and cutoff comparisons by the logarithmic mesh above. Dependent
levels in \eqref{tau} are piecewise rational powers. Convolve the
resulting individual weights in each group and subdivide its product
dyadically. The representation count within a group is bounded by
a factorial, and the small part is uniquely determined by the cutoff
$X^\eta$. Empty products have size one. After normalization, the total
cost of boxes and Fourier coefficient norms is polylogarithmic.
In particular the use of a representative imposes no extra
nonseparable assignment condition on a tuple.

\subsection{Prime and reverse sequences}
For the forward sequence we need, for any interval $I\subset[x_0,2x_0]$
and each of the preceding combined modulus weights $\lambda_q$,
\begin{equation}\label{innererr}
 \sum_q\lambda_q\left(\#\{p\in I\cap\PP:p\equiv-2\bmod q\}
 -\frac{\#(I\cap\PP)}{\ph(q)}\right)\ll_H X(\log X)^{-H}.
\end{equation}
Work first with $\Lambda$ restricted to $P^-\ge z_0$. With
$\mu_0(m)=\mu(m)\ind_{m\le X^{1/3}}$, use on $[1,X]$
\[
 \Lambda=\sum_{j=1}^3(-1)^{j-1}\binom3j
 \mu_0^{*j}*\mathbf 1^{*(j-1)}*\log .
\]
Indeed the third convolution power of the difference of the identity
and $\mu_0*\mathbf 1$ is supported above $X$. Roughness applies separately
to each variable. Split into dyadic ranges. A length between $X^{3\delta}$
and $X^{1/3+\delta/2}$ serves as $N$, the other positions forming a
divisor-bounded convolution.

For clarity, the single short sequence is $1$, $\log$ or $\mu$
restricted by roughness and an interval. Set
$R_0=d_0\prod_{l<z_0,\ l\in\PP}l$. For $\mu$ use
$\mu\ind_{(\cdot,R_0)=1}=\mu*\ind_{m\mid R_0^\infty}$, where the latter
indicator allows only prime factors of $R_0$. For the ordinary sequence
use $\mathbf1*(\mu\ind_{m\mid R_0})$. For $m\le\sqrt N$ apply
Siegel--Walfisz for M\"obius sums \cite[remark after Definition 3]{may}
or interval counting to the remaining
variable, and use partial summation for logarithms. Terms with $m$
sharing a prime with the progression modulus vanish on both sides.
For moduli beyond a sufficiently large power of $\log X$ direct counting
in one class and the bound for $1/\ph(q)$ suffice on the original
sequence. With Rankin exponent $1/\log z_0$,
\[
 \sum_{\substack{m>\sqrt N\\m\mid R_0^\infty}}m^{-1}
 \ll \tau_2(d_0)^{O(1)}(\log X)^{O(1)}
 \exp\{-c\delta(\log\log X)^3\}.
\]
Indeed $l^{1/\log z_0}\le e$ below $z_0$ and the other Euler factors
cost a constant each. This verifies the required uniform short-sequence
condition, including restrictions to subintervals.

Truncate divisor-bounded coefficients above $(\log X)^L$ and normalize.
For each product $v$ the total congruence weight in absolute value is
$\ll\tau_2(v+2)^{O(1)}$, and the main-term modulus sum costs at most
a logarithmic power. High divisor moments
$\sum_{n\le X}\tau_2(n)^j\ll_j X(\log X)^{O_j(1)}$ and Cauchy--Schwarz
make the discarded part negligible for large $L$. For example, on
the tail insert a factor $|\beta_m|/(\log X)^L$ and use the same moment
bounds after summing over divisors of $v$. The convolution estimate has
no product interval in its statement. Split both lengths into pieces
of ratio $1+(\log X)^{-L'}$. Edge boxes lie in corresponding narrow
bands at the endpoints, where the same moment argument gives arbitrary
saving for large $L'$. This avoids any oscillatory twist on the
Siegel--Walfisz sequence. On the interior boxes apply \eqref{pas},
taking the saving large enough for all subdivisions.

In the absence of such a medium length, only one or two ordinary
variables can be long. If one, it has length $\gg X^{1-15\delta}$.
Fix the other entries and use \cite[Lemma 5.4]{may} in the reduced
class, with partial summation when needed. A noncoprime fixed product
gives zero on both sides. Replacing the total rough count in that
lemma by the coprime count costs a negligible amount since prime
divisors of the modulus affecting rough numbers are at least $z_0$.
For two long variables the remaining length $M_0\ll X^{12\delta}$
and the moduli are $\ll X^{5/8}<(x_0/M_0)^{2/3-3\delta}$.
Use \cite[Proposition 5.2]{may}, which permits a logarithm on a long
variable. A logarithm on a remaining entry can be normalized separately.
The original divisor weights have bounded multiplicity. Dyadic endpoints
can be adjusted by differencing the decompositions of two initial
intervals into successive halves. Only boundedly many halves matter
on a fixed product box. This proves \eqref{innererr} after removing
prime powers by the moment bound and applying partial summation.
For primes in $I$ the coprimality restriction is automatic.

In reverse, the products for which we use \eqref{pas} have two or
three prime positions, all above $X^{.27}$, with the smallest
$\ll X^{1/3}$. Use the smallest as the single sequence. Its
Siegel--Walfisz property follows from that for primes, with at most
$\log_2\tau_2(d_0)$ distinct prime exceptions. The other coefficient
is bounded by two. Use fine boxes as before, now also at the ordering
boundaries. Fixing one of two nearly equal factors and counting the
other in a relative interval of length $O((\log X)^{-L'})$ costs at
most $O(X(\log X)^{O(1)-L'}+X^{1-c})$ tuples after summation, since each
position has a fixed power lower bound. The divisor moment argument
again applies, now with $v-2$. Modulus primes are below $X^{.21}$,
so the main term includes every product. This proves the corresponding
estimate with residue $+2$.

\section{The inner signed sum}\label{signed}
For primes $X/2<p<X-2$ sieve $p+2$. The change $h=p+1$ affects
only boundedly many endpoints. Let $S_b(z)$ count $b\mid p+2$ with
$P^-((p+2)/b)\ge X^{\rho z}$, and put $S=S_1$.
Use $w=.28$ and write $t,u,v$ for normalized exponents of successive
prime marks $q_1,q_2,q_3$. Buchstab's identity gives
\begin{align*}
 S(w)&=S(.08)-\sum_{.08\le t<w} S_{q_1}(t),\\
 S_{q_1}(t)&\le S_{q_1}(.04)
   -\sum_{.04\le u<\min(t,(\tau-t)/3)}S_{q_1q_2}(u),\\
 S_{q_1q_2}(u)&= S_{q_1q_2}(.04)
   -\sum_{.04\le v<u}S_{q_1q_2q_3}(v),
\end{align*}
where $\tau=\tau(t)$. The omitted terms in the middle line are
nonnegative deductions. Substitution gives signs $+,-,+,-$. Use
$d=4/7$ for the initial term and total level exponent $\tau$ for
the others. The prefix inequalities follow from $2t\le\tau$,
$t+3u\le\tau$ and $v\le u$. The last remaining exponent
$T=\tau-t-u-v$ satisfies $T\ge v$. The lower terms have parameter
at least two. All marks exceed the primes in their residual sieve.

In units of $H_X$ put
\[
 A_+(R,z)=2G(R/z)/R,\qquad A_-(R,z)=2J(R/z)/R .
\]
Indeed the sieve product is $(2C_2e^{-\gamma}+o(1))/\log(X^{\rho z})$.
The prescribed positions give factors $1/(q_i-1)$, hence measures
$\dd t/t$ and so on. At fixed $\rho$ the coefficients above carry
the common factor $1/\rho$. First use finite boxes and the distribution
estimates of Section \ref{dist}. Variable cutoffs can be bracketed by
monotonicity on finer fixed meshes. For variable levels one may use
the true support comparisons above or a smaller level in a box with
strict slack. Boundary strips have vanishing integral since all
exponents stay away from zero. Let the mesh tend to zero, then
$\eta/\sigma\to0$ and finally $\xi\downarrow0$.

The equations \eqref{delay} imply
$-\partial_z A_\pm(R,z)=A_\mp(R-z,z)/z$ on their active intervals.
The upper derivative vanishes for $z\ge R/3$. Integrating the last
two lines back therefore recovers $A_+(\tau-t,t)$, since the omitted
range has zero lower coefficient. Absorb $t\le1/7$ into the initial
lower term. On $[1/7,1/4]$ and $[1/4,.28]$ the remaining integrand is
$2/[t(\tau-t)]$. Thus the baseline is
\begin{equation}\label{base}
 B_0=\tfrac72\log3-4\log2-2\log(7/5).
\end{equation}
Only in the last, negative term, on certified boxes with $.08\le t\le.22$,
increase the total level to $W\ge\tau$ using Lemma \ref{alloc}. The gain is
\begin{equation}\label{gain}
 G_*=\iiint [A_+(T,v)-A_+(T+W-\tau,v)]\frac{\dd t\,\dd u\,\dd v}{tuv}.
\end{equation}
Elsewhere set $W=\tau$. Monotonicity makes every contribution nonnegative.

\subsection{Three reverse deductions}
Since $4\rho w>1$, at most three prime factors remain. Write
$a=.301$, $b=.49998$. Remove the triples and the two-prime products
whose smaller factor lies below $X^a$ or at least $X^b$. Sieve
the full products shifted by $-2$ from above. For triples and the low
band use level $X^{3\rho/5}$ with cutoff the cube root of the level,
as verified in Section \ref{dist}. For the high band use Lemma \ref{conv}
at levels approaching $1/2$ in exponent. Formula \eqref{mass} yields,
after taking limits, the three masses
\[
 T_3(w)=\int_w^{1/3}\frac{\log((1-2t)/t)}{t(1-t)}\dd t,\quad
 T_2=\log\frac{a(1-w)}{w(1-a)},\quad T_e=\log\frac{1-b}{b}.
\]
For the first, integrate the second exponent from $t$ to $(1-t)/2$.
The sieve coefficients at parameter three are $10/3,10/3,4$.
For exclusions in \eqref{budgets} use Lemma \ref{conv} with the
larger prime free. Counting that prime first bounds the normalized
mass by $(1+o(1))\sum_{r\in\mathcal R}1/[r(1-\log_X r)]$.
The upper coefficient is again four.

\subsection{A reproducible lower sum for the gain}\label{grid}
The accompanying certificate programs use integer or rational
arithmetic. We specify the rounding directions so that the finite
inequalities can be checked independently of the search.

With $s=T/v$, $-\partial_T A_+(T,v)=2D_0(s)/T^2$. Use $D_0=1$
up to 3 and on $[3,5]$ use
\[
 D_0(s)=1+\int_2^{s-1}\frac{\log(y-1)}y\dd y-
                 \frac{s\log(s-2)}{s-1}.
\]
Its derivative there is
$s(\log(s-2)-(s-1)/(s-2))/(s-1)^2<0$.
After 5 replace it by zero as a lower bound. The table below verifies
positivity at 5. The resulting derivative magnitude bound decreases
with $T$ and increases with $v$.

Take $m_0=50000$, $Z=10^{18}$. At $s=x'/m_0$ with $3<s\le5$ put
$z=(x'-3m_0)/(x'-m_0)\le1/2$. Sum $2z^j/j$ over odd $j\le63$
with powers scaled by $Z$ and rounded down after each multiplication
by $z^2$, starting with $\lfloor Zz\rfloor$. Use twice the floor of
each scaled quotient. The power errors are below $4/3$ units.
The total error is below
$64+(8/3)\sum_{j\le63,\ j\ {\rm odd}}1/j+8Z/(195\cdot2^{65})<160$.
Add 160 and round the subtraction term up. For the integral take
left sums rounded down, since $\log(y-1)/y$ increases on $[2,4]$.
Call the resulting lower table $D_i$ at $s=i/m_0$, taking $D_i=Z$
up to 3. Start $H_{m_0}=0$ and set
\[
 H_i-H_{i-1}=\left\lfloor\frac{2m_0D_i}{i(i-1)}\right\rfloor
 \quad(m_0<i\le5m_0).
\]
This integrates the kernel $2/s^2$ exactly against a lower step value
before rounding. Thus differences of $H$ are lower sums. The terminal
integers are $32823526112935644$ and $1437561278428648199$ for $D,H$.

Take $N=9000$. Use boxes of side $1/N$ with left corner $(i,j,k)/N$,
$.08N\le i<.22N$, $.04N\le k<j<i$ and
$i+1+3(j+1)\le N\tau((i+1)/N)$. Put $l=56N\tau(i/N)$,
$h'=56N\tau((i+1)/N)$. In units of $1/(56N)$ let
\[
 T_0=l-56(i+j+k),\quad V_0=56k,\qquad \Delta=W_0-h'-1 .
\]
Use only proposed integer levels $W_0\le35N$ with $\Delta>0$ passing
the whole-box test. In that test round $U$ down and the bound for $w$
up. To reproduce the proposals start at $h'$ and $35N$, test the
upper midpoint, move the lower endpoint to it on acceptance and the
upper endpoint to one below it otherwise, stopping when equal. No
optimality of this search is required. On this range $\tau$ increases
weakly and $\tau-t$ decreases, so $T_0$ bounds the starting exponent
from above and $V_0$ bounds $v$ from below in the scaled units.
Keep whole table intervals only, using
\[
 p_0=\lceil m_0T_0/V_0\rceil,\qquad
 q_0=\min(5m_0,\lfloor m_0(T_0+\Delta)/V_0\rfloor).
\]
If $q_0>p_0$ the box contributes at least the following integer in
units $1/Z$, by the derivative comparison and convexity of $1/t$.
\[
 \left\lfloor
 \frac{8N(H_{q_0}-H_{p_0})}{k(2i+1)(2j+1)(2k+1)}
 \right\rfloor .
\]
The first pass and a second pass enumerating subsets and sorting their
coverage intervals give the same totals. They share proposals and the
primitive table, which is also recomputed with arbitrary-precision integers.
\[
\begin{array}{rrr}
\toprule
\text{Whole boxes}&\text{Positive contributions}&\text{Integer sum}\\
\midrule
385320560&227699183&136245219405831247\\
\bottomrule
\end{array}
\]
Products use signed 128-bit arithmetic with intermediate magnitudes
below $10^{31}$. Since $u\le1/7$, $T\ge(\tau-t)/3\ge.13$ here and the
level increase is at most $3/56$, the scaled sum divided by $Z$ is at most
\[
 \frac{3}{56(.13)^2}\log(11/4)\log^2(25/7)<5.20 .
\]
Hence even the positive partial sums fit a signed 64-bit integer.

For $z=(1-3w)/(1-w)$ the substitution $v=(1-3t)/(1-t)$ gives
\begin{equation}\label{triple}
 T_3(w)=2\int_0^z\frac{\operatorname{arctanh}v}{1-v}\dd v
 =2\sum_{n=1}^{m}\frac{z^{n+1}}{n+1}
 \sum_{\substack{j\le n\\j\ {\rm odd}}}\frac1j+E_m,\quad
 0\le E_m\le\frac{2z^{m+2}}{1-z}.
\end{equation}
Bound the inner sum by $n$ for the tail. For $\log v$, $1\le v\le3$,
use the first $L$ odd terms of $2\operatorname{arctanh}((v-1)/(v+1))$.
At argument $z'$ the error is at most
$2(z')^{2L+1}/((2L+1)(1-(z')^2))$.
With $m=40,L=30$ this gives
\[
\begin{aligned}
 B_0&\ge .399609814856176,& G_*&\ge .136245219405831247,\\
 T_3&\le .058689860038256,& T_2&\le .101921131355917,\qquad
 4T_e\le .000320000000171 .
\end{aligned}
\]
Thus $B_0+G_*-\tfrac{10}{3}(T_3+T_2)-4T_e>.000165$.
Together with the exclusion bound this proves Proposition \ref{ip}.

\section{The affine two-form estimate}
We now prove Proposition \ref{op}. The switching idea is related to
double-sieve methods \cite{wu} and to the half-weight and three-factor
correction in \cite{switch}. We derive the estimate for unequal slopes
and keep track of the mass in the reverse direction.

\subsection{A pointwise weight and its mass}
Set $a=.19$, $b=.208$. Let $k(Y)$ count factors in $[x^a,x^b)$,
with multiplicity, and set
\[
 E(Y)=\ind_{P^-(Y)\ge x^a}\ind_{\Om(Y)\in\{3,4\}}(1-k(Y)/2)_+ .
\]
On $L_1(n)\in\PP$ sum respectively the roughness indicator, that indicator
times $k(Y)$, and $E(Y)$, calling the sums $S_1,S_2,T_E$.
The count of rough $Y$ with $\Om(Y)\le2$ is at least
\begin{equation}\label{weight}
 S_1-S_2/2-T_E .
\end{equation}
Indeed $k\ge2$ gives nonpositive weight. With $k\le1$, five or more
factors would imply $Y\ge x^{a+4b}=x^{1.022}$, impossible for large
$x$. The remaining positive weights on triples and quadruples are canceled.

On the full interval $[L_2(x),L_2(2x))$ the sum of $E$ equals
$(\lambda+o(1))a_2x/\log x$, where
$\lambda=I_3+I_4+(J_3+J_4)/2$. Here $I_j,J_j$ denote masses of
$j$-factor products with zero and one mark. Put
$g(u)=\log((1-2u)/u)/[u(1-u)]$, $p_*=b/(1-a)$, $q_*=b/(1-b)$. Then
\begin{align*}
 I_3&=\int_b^{1/3}g(u)\dd u,&
 I_4&=\int_{q_*}^{1/3}g(u)\log(u/q_*)\dd u,\\
 J_3&=\int_a^b\frac{\log((1-u-b)/b)}{u(1-u)}\dd u,&
 J_4&=\int_{p_*}^{1/3}g(u)\log\left(\frac{1-a}{a}
             \min\{q_*,u/b-1\}\right)\dd u .
\end{align*}
To see this, denote all masses with minimum exponent $y$ by $I_j(y)$.
By \eqref{mass}, $I_2(y)=\log((1-y)/y)$ for $0<y\le1/2$ and
\[
 I_j(y)=\int_y^{1/j}I_{j-1}(u/(1-u))\frac{\dd u}{u(1-u)}
\]
on its support, with zero beyond it. For one mark integrate over
$[a,b]$ with $I_{j-1}(b/(1-u))$ instead. Interchanging integrals gives
the displayed expressions.

\subsection{Uniform estimates after marking a divisor}
Write $A(n)=a'n+b'$ for the form to be sieved and $V(n)=cn+e$ for
the weighted form. Use $(A,V)=(L_2,L_1)$ with $W=\ind_\PP$,
$\lambda_*=1$, or $(L_1,L_2)$ with $W=E$, $\lambda_*=\lambda$.
Fix $\eta,\delta>0$ anew. Let $d$ be 1 or squarefree with every
prime factor at least $x^\eta$, $d\le x^{1/2-\delta}$. Define
\[
 D_d=\tfrac12-\log_x d,\quad B_d=\frac{2B}{\ph(d)D_d},\quad
 S_d(s)=\sum_{\substack{x\le n<2x\\d\mid A(n)}}W(V(n))
       \ind_{P^-(A(n)/d)\ge x^{D_d/s}}.
\]
Here $S_d(s)$ is local notation, distinct from the three sums in
\eqref{weight}. We use bounds
\begin{equation}\label{recur}
 B_d(\lambda_*J(s)+Q(s))\le S_d(s)
 \le B_d(\lambda_*G(s)-P(s)).
\end{equation}
Each inequality permits violations whose positive parts sum to $o(B)$
over all $d$. We use the lower bound for $2\le s\le6$ and the upper
for $1\le s\le6$, and both at 7 with zero corrections.

Here is the initial estimate $P=Q=0$. Both forms are primitive.
With $\Delta=a'e-b'c$, sieving $A$ from the progression of $V$ gives
density zero for $l\mid a'$, $1/l$ for $l\mid c,\ l\nmid a'$,
zero for $l\mid\Delta,\ l\nmid a'c$, and $1/(l-1)$ otherwise.
Indeed when $l\mid c$ the modulus grows from $c$ to $cl$ and every
lift is reduced. These factors satisfy
\[
 \prod_{l<z}(1-g(l))=(1+o(1))\frac{\ph(c)}c\SSS
 \frac{e^{-\gamma}}{\log z}.
\]
This follows prime by prime from $\nu(l)$, since all exceptional primes
are polylogarithmic. Prescribing $d$ costs $1/\ph(d)$. Further testing
$l\mid d$ on $A/d$ gives $1/l$ by lifting, changing the product by
$1+o(1)$ uniformly.

With residual sieve divisor $e'$, the tested modulus is $cde'$.
Use $de'\le x^{1/2-\eps}$ and the Bombieri--Vinogradov theorem
\cite[Theorem 17.1]{ked} or Lemma \ref{conv} for $E$. The fixed
polylogarithmic factor is absorbed by reducing $\eps$ to $\eps/2$
in the distribution theorem. Each product $de'$ admits only boundedly
many such $d$. Use the exact full mass before inserting its asymptotic
formula, so the initial factor $c/\ph(c)$ cancels. Since
$\sum_d1/\ph(d)=O_\eta(1)$ by the roughness and Mertens' theorem,
the summed positive errors are $o(B)$ on letting $x\to\infty$ and then
$\eps\downarrow0$. Near lower parameter 2 one can use nonnegativity
if the actual parameter falls below 2, as $J(s)=O_\delta(\eps)$ there.
Near upper parameter 1 one can use the cutoff at the square root of
the available level and $G=1$.

\subsection{Two ways to improve the upper estimate}
Apply Buchstab's identity from parameter 7, marking a least prime of
$A/d$ with exponent $z=\log_x p$. Write $D'=D_d$. The new budget is
$D'-z$ and the new parameter $u=(D'-z)/z$. In units $B_d$ the
measure is $D'\dd z/[z(D'-z)]=-\dd u/u$. First an upper estimate on
the children improves the lower estimate, then the new lower estimate
improves the upper one. By \eqref{delay} the uncorrected terms cancel
to the appropriate starting coefficients, leaving
\begin{equation}\label{ordinary}
 Q(s)=\int_{s-1}^{6}P(u)\frac{\dd u}u\quad(s\ge2),\qquad
 R(t)=\int_{t-1}^{6}Q(u)\frac{\dd u}u\quad(t\ge3).
\end{equation}
Use $R$ for the new upper improvement on $[3,6]$. On $[1,3]$
any improvement to the right within this interval extends to the left,
since $G=1$ and $S_d$ is nondecreasing.

Now let $2.4\le s<3<t<4$ with $k_0=t(1-1/s)\ge2$.
Start at parameter $t$. If $j$ counts prime factors of $A/d$ in
$[x^{D'/t},x^{D'/s})$, then
\[
 \ind_{j=0}\le 1-j/2+(j-2)_+/2.
\]
The first term uses $R(t)$. In the second, mark any prime in that
interval, retaining the cutoff $x^{D'/t}$ on the cofactor. Set
$u=t(1-z/D')$ to obtain measure $(1/u+1/(t-u))\dd u$ after reversing
limits. On $[k_0,t-1]$ one has $J(u)=\log(u-1)$. With
$C(s,t)=(t+s)\log(t/s)-2(t-s)$, the additional candidate for $P(s)$ is
\begin{align}
 &R(t)-\lambda_*\int_2^{t-1}\frac{\log(u-1)}u\dd u
      -.568\, C(s,t)\nonumber\\
 &\hspace{12mm}+\frac12\int_{k_0}^{t-1}(\lambda_*\log(u-1)+Q(u))
             \left(\frac1u+\frac1{t-u}\right)\dd u .\label{special}
\end{align}
We justify the absolute charge $.568\, C(s,t)$ next.

\subsection{The switched product sequence}
Terms with a repeated large prime factor can be discarded at power-saving
cost. More explicitly, for primes $\ge x^\kappa$ the number of relevant
multiples of squares in the interval for $A$ is $O(x^{1-\kappa+o(1)})$
by summing over integers. There are boundedly many markings per product.
Mark the smallest and second smallest primes in the indicated interval
and any one larger prime in it. This counts $(j-2)_+$ representations.
Write $l<u<v$ for their exponents relative to $D'\log x$. The remaining
factor has every prime factor at least $x^{D'u}$. Its parameter, up to
$o(1)$, is at least
\[
 \frac{(1-\log_x d)/D'-l-u-v}{u}\ge 2s-3\ge1.8.
\]
Indeed $(1-\log_x d)/D'\ge2$ and $v\le1/s$. The length of its
interval is $a'x$ divided by $d$ and the three primes. The density
of eligible residual factors is at most $(.568+o(1))/(D'u\log x)$.
To see this, the rough density in units of the reciprocal logarithm
of the cutoff is Buchstab's $\omega(y)$, by \eqref{mass} and separation
of the least factor. On $[1.8,2]$ it equals $1/y$, and on $[2,3]$
it equals $(1+\log(y-1))/y$. The interior maximum there is the root
of $z e^z=1$, below $.568$ by the first five exponential terms.
The bound propagates by $(y\omega(y))'=\omega(y-1)$. The parameter
stays in a compact interval for each fixed $\delta$.

For both directions $W(V)\le\ind_{P^-(V)\ge x^{1/6}}$.
Combine the marked products for an arbitrary subset of the allowed $d$.
Use one marked prime as a free position in Lemma \ref{conv}, leaving
the subset restriction on the single entry $d$. Expand the residual
rough factor into a bounded sorted list of primes. All nonunit entries
have all prime divisors above a common fixed power of $x$. The inequalities
use rational grid parameters, or can be bracketed by them.
Now sieve $V$ on the progression $A\equiv b'\bmod a'$ with the
\emph{same} cutoff $x^{1/6}$ for the entire subset. The tested modulus
is $a'e'$ with no $d$ factor, because $d$ is already an entry of the
sequence. The upper coefficient is four at limiting level $1/2$.
The local factor $\ph(a')/a'$ cancels as before.

More explicitly, for each $d$ the product mass before the progression
test is bounded by
\[
 \frac{(.568+o(1))a'x}{dD'\log x}
 \int_{1/t<l<u<v<1/s}\frac{\dd l\,\dd u\,\dd v}{l u^2 v}.
\]
After multiplying by the sieve coefficient, including the half in
the weight and dividing by $B_d$, this costs at most
\[
 (.568+o(1))\frac{\ph(d)}d
 \int_{1/t}^{1/s}\log(ut)\log(1/(us))\frac{\dd u}{u^2}
 =(.568+o(1))\frac{\ph(d)}d C(s,t)
\]
in the summed-error sense. The integral follows by parts.
In particular the reverse charge is independent of $\lambda$.
The uniform estimate for every subset applies to the set of all
violations, proving the claimed positive-part bound.

In the other recursion steps $D_{dp}\ge D_d/2$ and $p\ge x^{\delta/7}$,
so apply the previous estimate with $\delta/2,\min(\eta,\delta/7)$.
Each $dp$ has boundedly many predecessors. Repeated marks satisfy the
square estimate above. For a varying child parameter, first use a fixed
finite mesh, bracketing $S_{dp}$ by monotonicity and the continuous
main terms by uniform continuity. For stepped corrections partition
also at every jump and take the conservative value on each piece.
Then refine the mesh. The total normalized mass stays bounded and
the extremal choices at finitely many parameters preserve the error
assertion. This proves \eqref{recur} through any fixed number of steps.

\subsection{Directed numerical bounds}\label{outercert}
We give all parameters needed to reproduce the finite recursion in
\texttt{outer.py}. The unit is $10^{-17}$. For $1\le v\le3$ take
31 terms of the logarithm series used after \eqref{triple}, flooring
each term in these units. Adding 32 units gives an upper bound.

For the four mass integrals use 2048 equal midpoint panels per piece,
splitting $J_4$ at $q_*$. A bound of 20000 for the absolute second
derivative on each piece suffices. Indeed bounds for orders zero, one
and two of $1/[u(1-u)]$ on $[b,1/3]$ are $6.2,25,240$, and for
$\log(1/u-2)$ they are $1.1,11,60$. Hence $7,100,1300$ suffice
for $g$. The extra logarithms have bounds $1,21,425$ on their pieces.
For $J_3$ use $7,28,300$ and $2,2,4$ for the two factors.
The sum of the five midpoint errors, each at most
$20000(r-l)^3/(24\cdot2048^2)$, plus rounding is below $5\cdot10^{-6}$.
The computed value $.42792960708948556$ therefore gives
\begin{equation}\label{lambda}
 .427<\lambda<.42794.
\end{equation}

Use mesh $1/760$ up to 6. From $P=0$ perform twelve updates \eqref{ordinary},
\eqref{special}, taking the maximum with available candidates and zero.
For each of the following rows take the entries as $760t$, paired
in order with $760s=2280-19j$ for $j$ descending from the row length
to 1. The first two lines form a single row.
\[
\begin{array}{c@{\quad}l}
 1&2856,2841,2825,2809,2793,2775,2758,2739,2721,2701,2680,2659,\\
  &2637,2614,2590,2565,2539,2511,2482,2452,2421,2388,2353,2317\\
 E&2520,2509,2497,2484,2470,2455,2438,2418,2397,2373,2346,2315
\end{array}
\]
For \eqref{ordinary} integrate $1/u$ exactly up to downward logarithm
rounding, multiplying by the correction at the right endpoint.
For \eqref{special} integrate the $Q$ term on every mesh piece $[l,r]$
starting at $k_0$, with weight
$\tfrac12\log(r(t-l)/(l(t-r)))$ rounded down. For the two unweighted
integrals use 256 midpoint panels each. Their second derivatives in
absolute value are below 2 and 7 by differentiation using $u\ge2$,
$t-u\ge1$, $0\le\log(u-1)<1$. Both lengths are below $.759$.
The combined error with the half factor is at most
$.759^3(2+7/2)/(24\cdot256^2)$ plus rounding, below $2\cdot10^{-6}$.
The coefficient of $\lambda_*$ is checked positive after that allowance.
Use $.427$ for the reverse term, charge $C$ from above and deduct
$2\cdot10^{-6}$ in full. All other updates round down.
Take suffix maxima only on $[1,3]$. The integral improvements from
\eqref{ordinary} are nonincreasing, and the suffix operation preserves
that property. Use their right-endpoint lower steps after obtaining
the continuous integral bounds. Recompute $Q$ after the last update.

With subscripts indicating the two directions, the results are
\[
\begin{array}{lr}
\toprule
\text{Correction}&\text{Lower bound}\\
\midrule
 P_1(1)&.01805214839956064\\
 Q_1(50/19)&.01076359523308598\\
 P_E(1)&.00152454885653608\\
\bottomrule
\end{array}
\]
Put $A_0'=\log((1/2-a)/a)$ and $C_0'=\log((1/2-b)/b)$.
For $S_1$ take $d=1$ and parameter $50/19$. For $S_2$ mark a prime
of exponent $u\in[a,b)$ and use parameter $(1/2-u)/a$ between 1
and 2. The tabulated correction $P_1$ is constant on $[1,2.4]$ because
all special candidates have $s\ge 2.4$, and we take suffix maxima
down to 1. Thus $P_1(1)$ applies throughout this range. Integration of
$\dd u/[2u(1/2-u)]$ gives $A_0'-C_0'$. For $T_E$ use the reverse
upper estimate at 1, which covers every prime value of the first form.
Consequently
\begin{align*}
 \frac{S_1-S_2/2-T_E}{4B}
 &\ge\frac{A_0'+C_0'}2+Q_1(50/19)
   +\frac{P_1(1)}2(A_0'-C_0')-\lambda+P_E(1)+o(1)\\
 &\ge .00008703035693269+o(1).
\end{align*}
The two logarithms have positive coefficients after collection.
Raising $x^a$ to $Y^a$ loses $o(B)$ by the same marked upper estimate
on an exponent interval of width $O_C(\log\log x/\log x)$.
The band of products with smaller factor at least $Y^{.49999}$
costs at most $\log(.50001/.49999)+o(1)$ in these units, by
Lemma \ref{conv} and the reverse upper sieve at level approaching
$1/2$ with no correction. This logarithm is at most
$.00004000000000565$, leaving $.00004703035692704$ in the limit.
For an arbitrary exclusion use the same argument with $q$ free and
$p\in\mathcal P$. Counting $q$ first gives the upper bound asserted
in Proposition \ref{op}, completing its proof.

\section{A limit for a specified family of lower estimates}\label{limit}
We ask whether the inner proof can force $h+1$ prime simply by raising
the lower exponent in \eqref{inner}. We describe a model of signed
coefficients in units of $H_X$. It permits even those assignments of
sieve levels for which no distribution theorem is known.

Fix $0<w<1/2$, $0<a\le1/2$. First lower-bound the count with $h-1$
prime and $h+1$ free of primes below $X^w$. Deduct upper bounds for
all products of three or more primes and all two-prime products with
smaller factor below $X^a$. Each deduction starts from its full product
sequence and sieves $h-1$. Keep all larger two-prime products, since
an additional upper cutoff could only increase the deductions.
Let $\theta,\beta$ be the respective total forward and reverse budgets.

Factor out the initial mass and the measures $\dd u/u$ of marked primes.
At remaining budget $R$ and cutoff exponent $z>0$, allowable leaves
are $A_-(r,z)$ and $A_+(r,z)$ for $0<r\le R$. At $R\le0$ the only
starting bound is zero from below. One can weaken bounds, choose the
best bound in one direction, use monotonicity of the cutoff, or use
the zero lower bound. A split starts at $z_0<z$ and subtracts children
$(R-u,u)$ with measure $\dd u/u$ over $[z_0,z)$. An upper estimate
may omit children. A lower estimate must cover them all. Allow
measurable subdivisions, convergent integrals and finite depth, with
no change of weights, other leaf estimates or cancellation across
unevaluated terms. The final signed coefficient may be clipped at zero.

\begin{theorem}\label{barrier}
Under these rules, with $\theta=5/8$, a positive coefficient requires
\[
 \begin{array}{ll}
  a<.312352622938&(\beta=5/8),\\
  a<.311499536401&(\beta=3/5).
 \end{array}
\]
Even with $\theta=\beta=1$ the coefficient cannot be positive at $a=1/2$.
\end{theorem}
\begin{proof}
The comparison at every lower node is at most $A_-(R,z)$, and that
at every upper node at least $A_+(R,z)$. For lower nodes extend
$A_-=0$ at $R\le0$. At leaves this follows from the monotonicities
of $J(s)/s$ and $G(s)/s$. The cutoff rules are compatible since
$G,J$ are nondecreasing. For $R>0$, \eqref{delay} gives
\begin{align*}
 A_+(R,z_0)-A_+(R,z)&=\int_{z_0}^z A_-(R-u,u)\frac{\dd u}{u},\\
 A_-(R,z_0)-A_-(R,z)&=\int_{z_0}^z A_+(R-u,u)\frac{\dd u}{u}
                    \qquad(z\le R/2).
\end{align*}
In the first line the integrand vanishes from $R/3$ onwards.
Subtracting lower estimates on any subset costs at most that
integral. In the second line the upper estimates cost at least the
integral. If $z>R/2$ the lower coefficient is already nonpositive
by $R/2$ (or at $z_0$ if $z_0\ge R/2$), and subsequent upper
charges are nonnegative. This proves the comparison by induction.
It is preserved under finite partitions and convergent limits.

Let $y=1/w$ and write $\mathcal B(y)$ for the mass of rough products
in units $(X/2)/\log X$. For $0<w<1/2$, separating the smallest exponent in
\eqref{mass} and rescaling the others by the remaining exponent gives
\[
 \mathcal B(1/w)=1+\int_w^{1/2}
       \mathcal B((1-u)/u)\frac{\dd u}{u(1-u)} .
\]
For fixed $w$ only finitely many factor counts occur. Thus $\mathcal B$
is 1 on $(1,2]$, and we set $\mathcal B(1)=1$ by right continuity.
For $y>2$ we have $\mathcal B'(y)=\mathcal B(y-1)/(y-1)$.
By \eqref{delay} and induction on unit intervals,
$\mathcal B=G+J$. Put $\ell(t)=\log((1-t)/t)$ and $a'=\max(a,w)$.
The retained mass is $1+\ell(a')$. At $a=1/2$ a possible square at
$h+1=X$ has zero mass. Every unit removed costs at least $2/\beta$
since $G\ge1$. The signed coefficient $C_0$ before clipping satisfies
\begin{equation}\label{envelope}
 C_0\le\frac2\beta\{\Psi(y)+\ell(a')\},\qquad
 \Psi(y)=\frac{\beta}{\theta}J(\theta y)-\mathcal B(y)+1.
\end{equation}
For $\theta=\beta=1$ and $a=1/2$ this is $2(1-G(y))\le0$.

Now take the other two pairs of budgets. If $w\ge\theta/2$, the forward
lower coefficient is already at most zero. Otherwise replace $\ell(a')$
by the larger $\ell(a)$. The bound $\mathcal B(v)/v\ge1/2$ starts
on $[1,2]$ and propagates by the derivative formula. For $y\ge4$,
\[
 \Psi'(y)=\beta\frac{G(\theta y-1)}{\theta y-1}
           -\frac{\mathcal B(y-1)}{y-1}
 \le\frac{5/8}{3/2}-\frac12<0 .
\]
It suffices to maximize $\Phi(w)=\Psi(1/w)$ on $[1/4,5/16]$. There
are at most three factors of positive mass there, whence
\[
 \Phi(w)=\frac{\beta}{\theta}\log\frac{\theta-w}{w}-\ell(w)-T_3(w).
\]
The derivative has the sign of
\[
 Q_0(w)=w(1-w)\Phi'(w)
     =1+\log\frac{1-2w}{w}-\frac{\beta(1-w)}{\theta-w},\qquad
 Q_0'(w)=-\frac1{w(1-2w)}-\frac{\beta(1-\theta)}{(\theta-w)^2}<0.
\]
The following brackets enclose the unique zero $w_*$ and the solution
$a_*$ to $\Phi(w_*)+\ell(a_*)=0$.
{\small\[
\begin{array}{ccccc}
\toprule
\beta&w_-&w_+&a_-&a_+\\
\midrule
5/8&.29441941657763&.29441941657765&.312352622937&.312352622938\\
3/5&.29955767671514&.29955767671516&.311499536400&.311499536401\\
\bottomrule
\end{array}
\]}
For a direct rational check use \eqref{triple} with $m=35$ and
the log series with $L=50$. Check $Q_0(w_-)>0>Q_0(w_+)$.
All three magnitudes in $\Phi$ decrease on the bracket. For a lower
bound use $w_+$ in the positive term and $w_-$ in both deductions,
reversing these for an upper bound. Adding $\ell(a_-)$ to the lower
bound gives a positive number, and adding $\ell(a_+)$ to the upper
gives a negative one in each row. The exact comparisons are implemented
in \texttt{barrier.py}. A separate check in \texttt{alternate.py} uses
$u=1/t-3$ in $T_3$ and expands $\log(1+u)/(2+u)$ directly.
In each row all four sign tests have margins exceeding $7\cdot10^{-14}$. Hence positivity requires $a<a_*<a_+$.
\end{proof}

The restriction to the stated rules matters. In particular
\eqref{special} uses a change of weight and a switched estimate.
Theorem \ref{barrier} gives no upper bound on the number of twins.
Even the negative margins of the signed formula at $a=1/2$ on
$w\le5/16$ cannot extend uniformly to $w$ approaching $1/2$, where
the right side of \eqref{envelope} tends to zero.

\section*{Verification, contributions and disclosure}
\noindent\textbf{Reproducibility.}
The source package includes a separate \texttt{supplement.tex} with
the two complete C++ listings, \texttt{gain.cpp} and \texttt{verify\_grid.cpp}.
The \texttt{anc/} directory contains the Lean files, Python checks and
run logs. The five checks cover the integer table, error budgets,
inner and outer bounds, and comparison thresholds. The two grid
passes share proposals and the primitive table. The calculations certify the inequalities used here. We obtain no asymptotic equivalents.

\smallskip\noindent\textbf{Formal checks.}
Lean 4.19.0 checked 45 theorem declarations in four files.
\texttt{TWIncrement.lean} checks integer allocation results including
the prefix criterion. \texttt{Weights.lean} checks finite factor lists
with multiplicity, the pointwise and summed weight inequalities and
integer-power window boundaries. \texttt{Boundaries.lean} checks
sieve-weight algebra, exponent inequalities and arithmetic implications
of the numerical inputs. \texttt{Tree.lean} proves a finite integer
comparison by induction, with leaf comparisons, local drops and mass
identities supplied explicitly where required. The files use no proof
placeholders or user-declared axioms. The distribution theorems,
continuous integrals, numerical grid coverage, asymptotic estimates
and complete theorems of this paper have not been formalized.

\smallskip\noindent\textbf{Research direction and AI use.}
Rui Hao proposed studying special Goldbach decompositions that would imply the existence of infinitely many twin primes. He directed the progressive relaxation of the conditions and explicitly requested a strengthening of the third counting problem.
OpenAI's ChatGPT and Codex developed the mathematical arguments, including the sieve estimates, factor windows and comparison theorem. They performed the calculations and reference checks, wrote and ran the verification code, and drafted and reviewed the manuscript. The text was primarily generated by AI.
Rui Hao has checked and understood parts of this work but has not independently verified all the proofs. He has authorized public posting of this version on Hexagon.

\smallskip\noindent\textbf{License.} The author has selected HEX NOAI 1.0 for perpetual, non-exclusive distribution through Hexagon. No permission is granted to use this work or its supplements to train or fine-tune AI or machine-learning models.

\end{document}


\thispagestyle{plain}
{\color{link}\small\textsc{Computational supplement}\hfill 28 December 2026\par}
{\color{ink}\LARGE\bfseries Integer grid calculations for two factor windows\par}
{\large Rui Hao\par}
Companion to \emph{Two factor windows in short Goldbach decompositions}

\section*{What the two passes check}
Section 5 of the paper uses a lower bound for an integral over ordered exponent triples.
The first program chooses a level for each box of side $1/N$ and sums the certified
integer contributions. The second program traverses the boxes in a different order.
It checks coverage at the proposed levels by enumerating subsets and sorting the
resulting intervals. Both programs use the same proposals and the same primitive
table. The Python check in \texttt{anc/numerics/proof/checks.py} computes that table
by arbitrary-precision arithmetic.

For $N=9000$ the two passes give the following values. The final row is in units of
$10^{-18}$. It is a lower sum, with no optimality claim for the chosen levels.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Value\\
\midrule
Boxes visited & $385\,320\,560$\\
Positive terms & $227\,699\,183$\\
Integer sum & $136\,245\,219\,405\,831\,247$\\
\bottomrule
\end{tabular}
\end{center}
\section*{Reproducing the calculation}
The following pages give both complete C++17 listings. Copy the text of the
verbatim blocks from the source of this supplement, joining the consecutive
parts of each listing in order. Save the first as \texttt{gain.cpp} and the
second as \texttt{verify\_grid.cpp} in the same directory. The second listing
includes the first and replaces its main function. Use a compiler with signed
128-bit integer support and leave assertions enabled. The large grid takes
several minutes on a typical CPU.

\begin{quote}
\ttfamily
g++ -std=c++17 -O3 -UNDEBUG gain.cpp -o gain\\
g++ -std=c++17 -O3 -UNDEBUG verify\_grid.cpp -o verify\_grid\\
./gain\\
./verify\_grid
\end{quote}
Compare standard output with \texttt{gain.log} and \texttt{verify\_grid.log}
in \texttt{anc/numerics/evidence/}. The smaller runs in the first program
also report the result of a comparison rule. Only the new gain at $N=9000$
is used in the main estimate of the paper.

\section*{Scope and authorship}
The programs check finite inequalities. The analytic estimates and the
passage from the grid to the continuous bound are justified in the paper.
Rui Hao directed the research. OpenAI tools developed the programs and
assisted with the calculations and the preparation of this supplement.
The article's rights notice applies to this supplement.
\par
\parttitle{1a. Primitive table and subset data}
The table uses $K=50\,000$ as a mesh parameter local to this listing. The eight masks encode the possible subsets of the first three entries.

{\small\color{link}\texttt{gain.cpp}\hfill Lines 1--45}\par
\begingroup\fontsize{9}{10.7}\selectfont
\begin{verbatim}
// Closed integer certificate for the signed three-level Buchstab integral.
// Requires a compiler supporting __int128, e.g. g++ -std=c++17 -O3 gain.cpp.
// Every number used to certify the result is an integer. No input files.
#include <algorithm>
#include <cassert>
#include <cstdint>
#include <iostream>
#include <vector>
using I = std::int64_t;
using W = __int128_t;
constexpr I K = 50000, B = 1000000000000000000LL;
std::vector<I> H(5*K+1);

void table() {
    I J=0, D=B;
    for (I x=K+1; x<=5*K; ++x) {
        if (x>3*K) {
            I a=x-3*K, b=x-K, p=W(B)*a/b, L=0;
            for (I h=1; h<64; h+=2) {
                L+=2*(p/h);
                p=W(p)*a*a/(W(b)*b);
            }
            D=B+J-(W(L+160)*x+b-1)/b;
            J+=L/b;
        }
        assert(0<=D && D<=B);
        H[x]=H[x-1]+W(2*K)*D/(W(x)*(x-1));
    }
    assert(D==32823526112935644LL && H[5*K]==1437561278428648199LL);
    std::cout<<"D_end="<<D<<" H_end="<<H[5*K]<<"\n";
}

struct Grid {
    I H,L[3],sum[8],high[8],need[8],rem[8];
    Grid(I N, I i, I j, I k):H(56*N),L{56*i,56*j,56*k} {
        for(int M=0;M<8;M++){
            I b=0,rest=0,z=0;
            for(int a=0;a<3;a++){
                if((M>>a)&1) b+=L[a];
                else {z=std::max(z,rest+2*(L[a]+56));rest+=L[a]+56;}
            }
            sum[M]=b; high[M]=b+56*__builtin_popcount(M);
            need[M]=z; rem[M]=rest;
        }
    }
\end{verbatim}
\endgroup
\parttitle{1b. Coverage of the fifth entry}
For each interval of possible fourth entries, the code forms intervals on which one choice of subset works for a fifth entry. A gap triggers a subdivision, to depth at most three.

{\small\color{link}\texttt{gain.cpp}\hfill Lines 46--79}\par
\begingroup\fontsize{9}{10.7}\selectfont
\begin{verbatim}
    bool fifth(I lo4,I hi4,I cap,I v,I u,I g,int depth) const {
        I lo[16],hi[16]; int len=0;
        bool planned=false;
        for(int M=0;M<8;M++){
            if(need[M]>cap || high[M]>u) continue;
            if(rem[M]+2*hi4<=cap){
                planned=true;
                if(sum[M]>=v) return true;
                if(v-sum[M]<=hi4){
                    lo[len]=v-sum[M]; hi[len++]=u-high[M];
                }
            }
            if(high[M]+hi4<=u){
                planned=true;
                if(sum[M]+lo4>=v) return true;
                if(v-sum[M]-lo4<=hi4){
                    lo[len]=v-sum[M]-lo4; hi[len++]=u-high[M]-hi4;
                }
            }
        }
        if(!planned)return false;
        I at=g;
        while(at<hi4){
            I old=at;
            for(int x=0;x<len;x++)if(lo[x]<=at) at=std::max(at,hi[x]);
            if(old==at){
                if(!depth||hi4-lo4<=1)return false;
                I mid=(lo4+hi4)/2;
                return fifth(lo4,mid,cap,v,u,g,depth-1)&&
                    fifth(mid,hi4,cap,v,u,g,depth-1);
            }
        }
        return true;
    }
\end{verbatim}
\endgroup
\parttitle{1c. Level selection and contribution}
The fourth-entry test calls the preceding routine for uncovered intervals. The contribution uses only whole mesh intervals and rounds each term down.

{\small\color{link}\texttt{gain.cpp}\hfill Lines 80--125}\par
\begingroup\fontsize{9}{10.7}\selectfont
\begin{verbatim}
    bool check(I T) const {
        I cap=H-T, v=2*T-H, u=2*cap/3, g=u-v;
        I end=std::min(L[2]+56,(T-sum[7]+2)/3);
        I lo[8],hi[8]; int len=0; bool planned=false;
        for(int M=0;M<8;M++){
            if(need[M]>cap) continue;
            I l=v-sum[M],r=u-high[M];
            if(r<0)continue;
            if(l<=0)return true;
            planned=true;
            if(l<=end&&l<=r){lo[len]=l;hi[len++]=r;}
        }
        if(!planned)return false;
        I at=g;
        while(at<end){
            I old=at,next=end;
            for(int x=0;x<len;x++)if(lo[x]<=at) at=std::max(at,hi[x]);
                else next=std::min(next,lo[x]);
            if(at==old){
                if(!fifth(at,next,cap,v,u,g,3))return false;
                at=next;
            }
        }
        return true;
    }
    I improve(I lo) const {
        I hi=H*5/8;
        while(hi>lo) {
            I mid=(lo+hi+1)/2;
            if(check(mid))lo=mid;
            else hi=mid-1;
        }
        return lo;
    }
};

struct Certificate { I cells=0, gain=0; };
void add_cell(Certificate &r,I N,I i,I j,I k,I T,I delta) {
    if(delta<=0) return;
    I V=56*k, p=(K*T+V-1)/V, q=std::min(5*K,K*(T+delta)/V);
    if (p>=q) return;
    assert(K<=p && q<=5*K && H[q]>=H[p]);
    r.gain+=W(8*N)*(H[q]-H[p])/(W(k)*(2*i+1)*(2*j+1)*(2*k+1));
    ++r.cells;
}

\end{verbatim}
\endgroup
\parttitle{1d. The first traversal}
The three mesh sizes make it possible to compare the new levels with the simpler rule on the same set of boxes. The variable \texttt{top} is used only in the comparison.

{\small\color{link}\texttt{gain.cpp}\hfill Lines 126--171}\par
\begingroup\fontsize{9}{10.7}\selectfont
\begin{verbatim}
void run(I N) {
    assert(N%50==0 && N<=12000);
    auto theta=[&](I a,I b) {return std::min(28*(N+a),56*N-84*b);};
    auto tau=[&](I i) {return std::max(32*N,28*(N+i));};
    Certificate basic,updated;
    I cells=0;
    for(I i=2*N/25; i<11*N/50; ++i) {
        I hi=tau(i+1);
        for(I j=N/25; j<i; ++j) {
            if(168*(j+1)>hi-56*(i+1)) break;
            I a=theta(i+j,i+j+2);
            for(I k=N/25; k<j; ++k) {
                ++cells;
                I T=tau(i)-56*(i+j+k);
                if(T>=5*56*k) continue;
                // Cross-check by a simpler subset of the published prefix rules.
                I b=theta(i+j+k,i+j+k+3);
                I c=std::min(35*N-21*(k+1),56*N-112*(j+1));
                I e=theta(i+k,i+k+2), f=theta(j+k,j+k+2);
                I top=std::max(a,b);
                if(c>28*(N+i+1)) top=std::max(top,c);
                if(e>56*(i+2*j+k+4)) top=std::max(top,e);
                if(f>56*(2*i+j+k+4)) top=std::max(top,f);
                add_cell(basic,N,i,j,k,T,top-hi-1);
                // The new bound is computed independently of "top".
                Grid cell(N,i,j,k);
                I proposed=cell.improve(hi);
                if(proposed>hi+1) add_cell(updated,N,i,j,k,T,proposed-hi-1);
            }
        }
    }
    std::cout<<"N="<<N<<" boxes="<<cells<<" published_rules_cells="<<basic.cells
             <<" published_rules_gain="<<basic.gain<<" new_cells="<<updated.cells
             <<" new_gain="<<updated.gain<<std::endl;
    if(N==4500) {
        assert(cells==48044566 && basic.cells==26347443);
        assert(basic.gain==124286573936061402LL);
    }
}
#ifndef TW_INDEPENDENT_PASS
int main() {
    table();
    run(3000); run(4500); run(9000);
}
#endif

\end{verbatim}
\endgroup
\parttitle{2a. A second coverage test}
The second test sorts the admissible intervals. It considers every gap for the fourth entry and requires full coverage for the fifth entry.

{\small\color{link}\texttt{verify\_grid.cpp}\hfill Lines 1--52}\par
\begingroup\fontsize{9}{10.7}\selectfont
\begin{verbatim}
// Independent verification of the intervals accepted by gain.cpp, using
// all-subset enumeration, sorting and complement intervals. No optimization
// of the proposed level is assumed. Only the proposal generator and integer
// primitive table are shared. checks.py rederives that table independently.
#define TW_INDEPENDENT_PASS
#include "gain.cpp"
#include <array>
#include <utility>

using Seg = std::pair<I,I>;
struct Verify {
    I d,budget,low,high,small;
    Seg items[4];
    Verify(I N,I i,I j,I k,I level):d(level),budget(56*N-d),
        low(2*d-56*N),high(2*budget/3),small(high-low),
        items{{56*i,56*i+56},{56*j,56*j+56},{56*k,56*k+56},{0,0}} {
        assert(7*d>=4*56*N && 8*d<=5*56*N && small>=0);
    }
    // n=3: find all uncovered ranges of fourth entries.
    // n=4: find whether all fifth entries are covered uniformly for x4.
    bool covers(int n,I limit) {
        Seg union_list[17]; int size=0;
        bool prepared=false;
        for (int bits=0;bits<(1<<n);++bits) {
            I l=0,h=0,left=0;
            bool ok=true;
            for(int t=0;t<n;++t) {
                auto [a,b]=items[t];
                if(bits & (1<<t)) { l+=a; h+=b; }
                else {
                    if(left+2*b>budget){ok=false; break;}
                    left+=b;
                }
            }
            if(!ok || h>high) continue;
            prepared=true;
            if(l>=low || limit<=small) return true;
            I a=std::max(I(0),low-l), b=std::min(limit,high-h);
            if(a<=b)union_list[size++]={a,b};
        }
        if(!prepared) return false;
        union_list[size++]={0,std::min(small,limit)};
        std::sort(union_list,union_list+size);
        I now=0;
        for (int i=0;i<size;++i) {
            auto [a,b]=union_list[i];
            if(now<a && (n==4 || !fourth(now,a,3)))return false;
            now=std::max(now,b);
            if(now>=limit)return true;
        }
        return n==3 && fourth(now,limit,3);
    }
\end{verbatim}
\endgroup
\parttitle{2b. The second traversal}
The outer loop now runs over $j$. Successive integer divisions give the same floor as division by the product of the positive denominators.

{\small\color{link}\texttt{verify\_grid.cpp}\hfill Lines 53--107}\par
\begingroup\fontsize{9}{10.7}\selectfont
\begin{verbatim}
    bool fourth(I a,I b,int n) {
        items[3]={a,b};
        if(covers(4,b))return true;
        if(n==0 || b-a<2)return false;
        const I m=a+(b-a)/2;
        return fourth(a,m,n-1) && fourth(m,b,n-1);
    }
    bool verify() {
        I prefix=0;
        for(int i=0;i<3;++i) {
            assert(prefix+2*items[i].second<=d);
            prefix+=items[i].second;
        }
        I start=items[0].first+items[1].first+items[2].first;
        return covers(3,std::min(items[2].second, (d-start+2)/3));
    }
};
int main(){
    table();
    constexpr I N=9000;
    I cells=0, valid=0, nonzero=0;
    W total=0;
    for(I j=N/25;j<=N/7;++j)for(I i=std::max(2*N/25,j+1);i<11*N/50;++i){
        I end=std::max(28*(N+i+1),32*N);
        if(end<56*(i+1+3*(j+1)))continue;
        for(I k=j-1;k>=N/25;--k) {
            ++cells;
            I T=std::max(28*(N+i),32*N)-56*(i+j+k);
            I lo=(T*K-1)/(56*k)+1;
            if(lo>=5*K)continue;
            I D=Grid(N,i,j,k).improve(end);
            if(D<=end+1)continue;
            I hi=std::min(5*K, (T+D-end-1)*K/(56*k));
            if(hi<=lo)continue;
            assert(lo>=K);
            Verify judge(N,i,j,k,D);
            if (!judge.verify()) {
                std::cerr<<"Coverage failed "<<i<<' '<<j<<' '<<k<<' '<<D<<std::endl;
                return 2;
            }
            ++valid;
            W add=W(H[hi]-H[lo])*N*8;
            // Successive flooring is valid for an integer denominator product.
            for(I denom:{2*i+1,2*j+1,2*k+1,k})add/=denom;
            nonzero+=add>0;
            total+=add;
        }
    }
    assert(total>0 && total<W(9)*B);
    std::cout<<"N="<<N<<" cells="<<cells<<" full_cover="<<valid
             <<" positive_integer_cells="<<nonzero<<" gain="<<I(total)<<std::endl;
    assert(cells==385320560 && valid==227699183 && total==136245219405831247LL);
    return 0;
}

\end{verbatim}
\endgroup